\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Algebraic Coding Theory: Fundamental Bounds, the MacWilliams Identity, and the Perfect Hamming--Simplex Family in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{CodingTheory.lean}, namespace \texttt{CodingTheory}) establishing the core theory of finite block codes, binary linear codes, and the Hamming--Simplex code family. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) the Hamming metric on $(\mathrm{Fin}\,q)^n$, a constructive midpoint interpolation lemma, and exact iff characterizations of $s$-error detection ($d_{\min} \ge s + 1$) and unique $t$-error correction ($d_{\min} \ge 2t + 1$); (ii) the exact Hamming ball volume formula, the Hamming (sphere-packing) bound, the Singleton bound, a constructive greedy Gilbert--Varshamov lower bound, and the binary Plotkin bound together with its sharpened odd-cardinality refinement; (iii) binary linear codes over $\mathbb{F}_2$, dual codes, Boolean character orthogonality, the full division-free MacWilliams weight enumerator identity $|C|\,W_{C^\perp}(X,Y) = W_C(X+Y, X-Y)$ over $\mathbb{Z}$, exact dual cardinality $|C|\,|C^\perp| = 2^n$, double-dual equality $(C^\perp)^\perp = C$, the alternating parity sum, the total-weight identity, and properties of self-orthogonal and self-dual codes; (iv) parity-check matrices, syndromes, exact minimum-distance criteria (general and for $d \ge 3, 4$), and the surjective-syndrome cardinality formula; (v) the infinite family of binary Hamming codes $\mathrm{Ham}(r)$ of length $n = 2^r - 1$, proving $|{\mathrm{Ham}(r)}| = 2^{2^r - 1 - r}$ ($r \ge 1$), exact minimum distance $3$ ($r \ge 2$), perfection (equality in the Hamming bound and unique covering radius~$1$), and full correctness of an explicit syndrome decoder; and (vi) extended Hamming codes $\widehat{\mathrm{Ham}}(r)$ (exact minimum distance~$4$ for $r \ge 2$ and self-duality of the $[8,4,4]$ code) together with dual Simplex codes $\mathrm{Sim}(r) = \mathrm{Ham}(r)^\perp$ (constant nonzero weight $2^{r-1}$, equidistance, exact Plotkin-bound tightness, and the closed-form MacWilliams weight enumerator of $\mathrm{Ham}(r)$). All 47 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with \texttt{hammingDist\_comm} using only \texttt{propext}).
\end{abstract}


\section{Introduction}
Algebraic coding theory studies the fundamental trade-offs between block length $n$, code size $|C|$, and minimum Hamming distance $d$ over a finite alphabet of size $q$ \cite{macwilliams1977,huffman2003,vanlint1999}. Its foundational pillars include the metric characterizations of error detection and correction, the classical packing and covering bounds (Hamming, Singleton, Gilbert--Varshamov, and Plotkin), the duality and MacWilliams weight-enumerator theory of linear codes, and the canonical infinite family of perfect binary Hamming codes and their equidistant Simplex duals.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{CodingTheory.lean}, namespace \texttt{CodingTheory}). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 47 declarations are archived in \texttt{anc/verification.log}.

\section{The Hamming Metric and Error Detection/Correction}

We represent $q$-ary words of length $n$ as functions $\mathrm{Vec}(n, q) := \mathrm{Fin}\,n \to \mathrm{Fin}\,q$ equipped with constructive decidable equality (\texttt{instDecidableEqVec}) and a duplicate-free exhaustive enumeration \texttt{allVecs n q} of length $q^n$ (\texttt{length\_allVecs}, \texttt{mem\_allVecs}, \texttt{nodup\_allVecs}). Finite sums over $\mathrm{Fin}\,n$ and lists are developed constructively (\texttt{finSum}, \texttt{finXor}, \texttt{listSum}, \texttt{listSumInt}), together with list cardinality bounds via erasure (\texttt{length\_le\_of\_subset\_nodup}, \texttt{length\_le\_of\_injOn}) and involution-based sum reindexing (\texttt{listSumInt\_perm\_bijection}).

\begin{definition}[Hamming Distance]
For $u, v \in \mathrm{Vec}(n, q)$, the Hamming distance is
\[
d_H(u, v) := \sum_{i \in \mathrm{Fin}\,n} \mathbf{1}[u(i) \ne v(i)] \qquad (\texttt{hammingDist}).
\]
\end{definition}

The formalization verifies the metric axioms: $d_H(u, u) = 0$ (\texttt{hammingDist\_self}), identity of indiscernibles $d_H(u, v) = 0 \iff u = v$ (\texttt{hammingDist\_eq\_zero\_iff}), symmetry (\texttt{hammingDist\_comm}), the triangle inequality $d_H(u, w) \le d_H(u, v) + d_H(v, w)$ (\texttt{hammingDist\_triangle}), and the length bound $d_H(u, v) \le n$ (\texttt{hammingDist\_le\_n}).

\begin{lemma}[Midpoint Interpolation]
For all $u, v \in \mathrm{Vec}(n, q)$ and every $k \le d_H(u, v)$, there exists $m \in \mathrm{Vec}(n, q)$ such that $d_H(u, m) = k$ and $d_H(m, v) = d_H(u, v) - k$ (\texttt{exists\_between\_hamming}).
\end{lemma}
\begin{proof}
By induction on $n$, splitting on whether $u(0) = v(0)$. If they agree, keep $u(0)$ and interpolate on the tail with parameter $k$. If they differ and $k = 0$, take $m = u$; if $k = k' + 1$, place $v(0)$ at position~$0$ and interpolate on the tail with parameter $k'$.
\end{proof}

A code $C$ has minimum distance at least $d$ (\texttt{HasMinDist C d}) if $d \le d_H(u, v)$ for all distinct $u, v \in C$. It \emph{detects up to $s$ errors} (\texttt{DetectsErrors C s}) if no word at distance $1 \le d_H(c, e) \le s$ from a codeword $c \in C$ lies in $C$. It \emph{uniquely corrects up to $t$ errors} (\texttt{CorrectsErrors C t}) if whenever $c, c' \in C$ both lie within distance $t$ of a received word $r$, we have $c' = c$.

\begin{theorem}[Error Detection and Correction Characterizations]
For any code $C \subseteq \mathrm{Vec}(n, q)$:
\begin{enumerate}
\item $C$ detects up to $s$ errors if and only if $C$ has minimum distance at least $s + 1$ (\texttt{detectsErrors\_iff}).
\item $C$ uniquely corrects up to $t$ errors if and only if $C$ has minimum distance at least $2t + 1$ (\texttt{correctsErrors\_iff}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) follows immediately from identity of indiscernibles. For~(2), sufficiency follows from the triangle inequality via disjointness of radius-$t$ Hamming balls (\texttt{balls\_disjoint\_of\_minDist}). For necessity, if distinct $u, v \in C$ satisfy $d_H(u, v) \le 2t$, apply \texttt{exists\_between\_hamming} with $k = \min(t, d_H(u, v))$ to obtain $m$ with $d_H(u, m) \le t$ and $d_H(v, m) \le t$, contradicting unique correction.
\end{proof}

\section{Fundamental Combinatorial Bounds}

Define binomial coefficients $\binom{n}{k}$ by Pascal's recurrence (\texttt{choose}) and the Hamming ball volume polynomial
\[
V_q(n, t) := \sum_{k=0}^{t} \binom{n}{k} (q - 1)^k \qquad (\texttt{volSum n q t}).
\]
Pascal's identity yields the coordinate-splitting recurrence
\[
V_q(n + 1, t + 1) = V_q(n, t + 1) + (q - 1) V_q(n, t) \qquad (\texttt{volSum\_succ\_n}).
\]
The closed Hamming ball $B_q(x, t) := \{y \in \mathrm{Vec}(n, q) \mid d_H(x, y) \le t\}$ (\texttt{hammingBall}) satisfies $|B_q(x, t)| = V_q(n, t)$ (\texttt{hammingBall\_card}), proved by induction on $n$ matching \texttt{volSum\_succ\_n}.

\begin{theorem}[Classical Bounds on $q$-ary Codes]
Let $C \subseteq \mathrm{Vec}(n, q)$ be a duplicate-free code.
\begin{enumerate}
\item \textbf{Hamming (Sphere-Packing) Bound:} If $\mathrm{HasMinDist}(C, 2t + 1)$, then
\[
|C| \cdot V_q(n, t) \le q^n \qquad (\texttt{hamming\_bound}).
\]
\item \textbf{Singleton Bound:} If $\mathrm{HasMinDist}(C, d)$ and $1 \le d \le n + 1$, then
\[
|C| \le q^{n + 1 - d} \qquad (\texttt{singleton\_bound}).
\]
\item \textbf{Gilbert--Varshamov Lower Bound:} For all $n, q$ and $d \ge 1$, there exists a duplicate-free code $C \subseteq \mathrm{Vec}(n, q)$ with $\mathrm{HasMinDist}(C, d)$ satisfying
\[
q^n \le |C| \cdot V_q(n, d - 1) \qquad (\texttt{gilbert\_varshamov\_bound}).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), the balls $B_q(c, t)$ for $c \in C$ are pairwise disjoint inside \texttt{allVecs n q} by \texttt{balls\_disjoint\_of\_minDist}, so \texttt{nodup\_flatMap\_disjoint} and \texttt{length\_le\_of\_subset\_nodup} give $|C|\,V_q(n, t) \le q^n$. For~(2), projecting onto the first $n + 1 - d$ coordinates (\texttt{prefixProj}) is injective on $C$, since two vectors agreeing on the first $k$ coordinates differ on at most $n - k = d - 1 < d$ coordinates (\texttt{hammingDist\_le\_of\_prefixProj\_eq}). For~(3), the greedy builder \texttt{gvBuild} scans \texttt{allVecs n q} and inserts each word at distance $\ge d$ from all previously accepted words; every word in $\mathrm{Vec}(n, q)$ is covered by a ball of radius $d - 1$ around some codeword (\texttt{gvBuild\_invariants}), yielding the covering inequality.
\end{proof}

For binary words $\mathrm{BVec}(n) := \mathrm{Fin}\,n \to \mathrm{Bool}$, we prove a distance-preserving embedding \texttt{bvecToVec} into $\mathrm{Vec}(n, 2)$ (\texttt{bdist\_eq\_hammingDist}), inheriting the binary Hamming bound (\texttt{bhamming\_bound}). Double counting pairwise distances over coordinates gives the Plotkin bounds \cite{macwilliams1977}:

\begin{theorem}[Binary Plotkin Bound and Odd Refinement]
Let $C \subseteq \mathrm{BVec}(n)$ be duplicate-free with minimum distance $\ge d$ and $n < 2d$.
\begin{enumerate}
\item $|C| \cdot (2d - n) \le 2d$ (\texttt{plotkin\_bound}).
\item If $|C|$ is odd and $|C| \ge 3$, then $|C| \cdot (2d - n) \le n$ (\texttt{plotkin\_bound\_odd}).
\end{enumerate}
\end{theorem}
\begin{proof}
Let $m = |C|$ and let $k_i$ be the number of codewords with bit~$1$ in coordinate $i$. Swapping the order of summation gives $\sum_{u,v \in C} d_H(u, v) = \sum_{i} 2k_i(m - k_i)$ (\texttt{pair\_bdist\_sum\_eq}), while minimum distance gives $m(m-1)d \le \sum_{u,v \in C} d_H(u, v)$ (\texttt{pair\_bdist\_sum\_ge}). The integer identity $4k(m - k) + (m - 2k)^2 = m^2$ (\texttt{four\_mul\_add\_diff\_sq}) yields $4k_i(m - k_i) \le m^2$ in general and $4k_i(m - k_i) \le m^2 - 1$ when $m$ is odd (since $|m - 2k_i| \ge 1$). Multiplying the lower bound by~$2$ and canceling $m$ (or $m - 1$ in the odd case) establishes both inequalities without division.
\end{proof}

\section{Binary Linear Codes, Duality, and the MacWilliams Identity}

Binary vectors form an $\mathbb{F}_2$-vector space under bitwise XOR (\texttt{bxor}) with zero vector $0$ (\texttt{bzero}), all-ones vector $\mathbf{1}$ (\texttt{bones}), Hamming weight $\mathrm{wt}(u)$ (\texttt{bweight}), and inner product $u \cdot v = \bigoplus_i (u_i \land v_i)$ (\texttt{bdot}). Distance is translation-invariant and satisfies $d_H(u, v) = \mathrm{wt}(u \oplus v)$ (\texttt{bdist\_eq\_bweight\_bxor}).

A computable predicate $P : \mathrm{BVec}(n) \to \mathrm{Bool}$ is a \emph{binary linear code} (\texttt{IsLinearCode P}) if $P(0) = \mathrm{true}$ and $P$ is closed under $\oplus$. Writing \texttt{codeList P} for the duplicate-free list of codewords and $|P| := \texttt{codeCard P}$ for its cardinality, minimum distance equals minimum nonzero weight (\texttt{linearCode\_minDist\_eq\_minWeight}). The \emph{dual code} is $P^\perp(w) \iff \forall c \in P,\; c \cdot w = 0$ (\texttt{dualPred}), which is again linear (\texttt{dualPred\_isLinear}).

Define the Boolean character $\chi(b) = (-1)^b \in \mathbb{Z}$ (\texttt{signBit}), which satisfies $\chi(a \oplus b) = \chi(a)\chi(b)$ (\texttt{signBit\_xor}).

\begin{lemma}[Character Orthogonality and Hadamard Factorization]
\leavevmode
\begin{enumerate}
\item For any binary linear code $P$ and any $u \in \mathrm{BVec}(n)$,
\[
\sum_{c \in P} \chi(c \cdot u) = \begin{cases} |P| & \text{if } u \in P^\perp, \\ 0 & \text{otherwise} \end{cases}
\qquad (\texttt{code\_char\_sum}).
\]
\item For every $c \in \mathrm{BVec}(n)$ and all $X, Y \in \mathbb{Z}$,
\[
\sum_{u \in \mathrm{BVec}(n)} \chi(c \cdot u)\, X^{n - \mathrm{wt}(u)} Y^{\mathrm{wt}(u)}
= (X + Y)^{n - \mathrm{wt}(c)} (X - Y)^{\mathrm{wt}(c)}
\qquad (\texttt{vec\_char\_weight\_sum}).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), if $u \in P^\perp$ every summand equals $1$; otherwise pick $c_0 \in P$ with $c_0 \cdot u = 1$, and reindex the sum along the involution $c \mapsto c \oplus c_0$ (\texttt{listSumInt\_perm\_bijection}), which negates the sum and forces it to vanish. Part~(2) follows by induction on $n$, splitting \texttt{allBVecs (n+1)} according to $u_0 \in \{\mathrm{false}, \mathrm{true}\}$ and factoring out $(X + Y)$ if $c_0 = 0$ or $(X - Y)$ if $c_0 = 1$.
\end{proof}

Defining the homogeneous bivariate weight enumerator $W_P(X, Y) := \sum_{c \in P} X^{n - \mathrm{wt}(c)} Y^{\mathrm{wt}(c)} \in \mathbb{Z}$ (\texttt{weightEnum}), swapping the double sum yields the division-free MacWilliams identity:

\begin{theorem}[MacWilliams Identity and Duality Consequences]
For every binary linear code $P \subseteq \mathrm{BVec}(n)$:
\begin{enumerate}
\item \textbf{MacWilliams Identity:} For all $X, Y \in \mathbb{Z}$,
\[
|P| \cdot W_{P^\perp}(X, Y) = W_P(X + Y, X - Y) \qquad (\texttt{macwilliams\_identity}).
\]
\item \textbf{Dual Cardinality:} $|P| \cdot |P^\perp| = 2^n$ (\texttt{linearCode\_card\_mul\_dual}).
\item \textbf{Double-Dual Equality:} $(P^\perp)^\perp = P$ pointwise (\texttt{dual\_dual\_eq}).
\item \textbf{Alternating Parity Sum:} $|P| \sum_{u \in P^\perp} (-1)^{\mathrm{wt}(u)} = 2^n \mathbf{1}[\mathbf{1} \in P]$ (\texttt{dual\_alt\_weight\_sum}), and $\mathbf{1} \in P \iff \forall u \in P^\perp,\; \mathrm{wt}(u) \equiv 0 \pmod 2$ (\texttt{allOnes\_mem\_iff\_dual\_even}).
\item \textbf{Total-Weight Identity:} If every coordinate is nonzero on some codeword of $P$, then $2 \sum_{c \in P} \mathrm{wt}(c) = n\,|P|$ (\texttt{linearCode\_total\_weight\_eq}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) rewrites $|P|\,W_{P^\perp}(X,Y)$ via \texttt{code\_char\_sum}, swaps the sums (\texttt{listSumInt\_comm}), and evaluates the inner sum via \texttt{vec\_char\_weight\_sum}. Setting $(X, Y) = (1, 1)$ gives~(2) because only $c = 0$ survives on the right. Part~(3) follows from $P \subseteq (P^\perp)^\perp$ and $|P| = |(P^\perp)^\perp|$ (by~(2) applied twice). Setting $(X, Y) = (1, -1)$ gives~(4), where only $c = \mathbf{1}$ survives on the right. Part~(5) double-counts ones by coordinate, pairing each $c \in P$ with $c \oplus c_0$ where $(c_0)_i = 1$.
\end{proof}

We also verify that every codeword in a self-orthogonal code ($u \cdot v = 0$ for all $u, v \in P$) has even weight (\texttt{selfOrthogonal\_even\_weight}), and that every self-dual code ($P^\perp = P$) contains $\mathbf{1}$ (\texttt{selfDual\_allOnes\_mem}) and satisfies $|P|^2 = 2^n$ (\texttt{selfDual\_card\_sq}).

\section{Parity-Check Matrices and Syndrome Decoding}

For any parity-check matrix $H : \mathrm{Fin}\,m \to \mathrm{BVec}(n)$, define the syndrome $\mathrm{syn}_H(v)_i := H_i \cdot v$ (\texttt{syndrome}), the $j$-th column $\mathrm{col}_H(j)_i := H_i(j)$ (\texttt{col}), and the linear kernel code $\ker(H) := \{v \mid \mathrm{syn}_H(v) = 0\}$ (\texttt{parityCheckPred}). Linearity gives $\mathrm{syn}_H(c \oplus e) = \mathrm{syn}_H(e)$ for $c \in \ker(H)$ (\texttt{syndrome\_corrupt}) and $\mathrm{syn}_H(e_j) = \mathrm{col}_H(j)$ (\texttt{syndrome\_basis}).

Using the explicit support list \texttt{support v} of length $\mathrm{wt}(v)$ (\texttt{length\_support}), the formalization establishes:
\begin{itemize}
\item \textbf{General Criterion (\texttt{kerH\_minDist\_ge\_iff}):} $\mathrm{HasMinDist}(\ker H, d)$ iff $\mathrm{syn}_H(v) \ne 0$ for every $v$ with $1 \le \mathrm{wt}(v) < d$.
\item \textbf{Distance-$3$ Criterion (\texttt{kerH\_minDist\_ge\_3\_iff}):} $\mathrm{HasMinDist}(\ker H, 3)$ iff all columns of $H$ are nonzero and pairwise distinct.
\item \textbf{Distance-$4$ Criterion (\texttt{kerH\_minDist\_ge\_4\_of\_cols}):} If all columns are nonzero, pairwise distinct, and no three sum to $0$, then $\mathrm{HasMinDist}(\ker H, 4)$.
\item \textbf{Surjective-Syndrome Cardinality (\texttt{kerH\_card\_mul\_of\_surj}):} If $\mathrm{syn}_H$ is surjective onto $\mathrm{BVec}(m)$, then $|\ker H| \cdot 2^m = 2^n$ (since every fiber is a coset $c_0 \oplus \ker H$ of size $|\ker H|$).
\end{itemize}

\section{The Infinite Family of Perfect Binary Hamming Codes}

We define mutually inverse little-endian bit conversions $\mathrm{bvecVal} : \mathrm{BVec}(r) \to \mathbb{N}$ and $\mathrm{natToBVec}\,r : \mathbb{N} \to \mathrm{BVec}(r)$ (\texttt{bvecVal\_lt}, \texttt{bvecVal\_natToBVec}, \texttt{natToBVec\_bvecVal}, \texttt{bvecVal\_eq\_zero\_iff}). For each $r \ge 1$, set $n_r := 2^r - 1$ (\texttt{hamLen r}) and define the Hamming parity-check matrix $H_r : \mathrm{Fin}\,r \to \mathrm{BVec}(n_r)$ by $(H_r)_{i,j} := \mathrm{testBit}(j + 1, i)$ (\texttt{hammingH r}), so the columns enumerate all $2^r - 1$ nonzero vectors in $\mathbb{F}_2^r$. Set $\mathrm{Ham}(r) := \ker(H_r)$ (\texttt{hammingCode r}).

\begin{theorem}[Structure, Perfection, and Decoding of $\mathrm{Ham}(r)$]
\leavevmode
\begin{enumerate}
\item For every $r \ge 1$, $|\mathrm{Ham}(r)| = 2^{2^r - 1 - r}$ (\texttt{hammingCode\_card}).
\item For every $r$, $\mathrm{Ham}(r)$ has minimum distance $\ge 3$ (\texttt{hammingCode\_minDist\_ge\_3}); for every $r \ge 2$, it contains the explicit weight-$3$ codeword $e_0 \oplus e_1 \oplus e_2$ (\texttt{hammingCode\_has\_weight\_3}), so its exact minimum distance is~$3$ (\texttt{hammingCode\_minDist\_eq\_3}).
\item \textbf{Perfection:} For every $r \ge 1$, $\mathrm{Ham}(r)$ meets the Hamming bound with exact equality:
\[
|\mathrm{Ham}(r)| \cdot V_2(2^r - 1, 1) = 2^{2^r - 1} \qquad (\texttt{hammingCode\_isPerfect}).
\]
\item \textbf{Verified Syndrome Decoder:} Define \texttt{hammingDecode r y} to return $y$ if $v := \mathrm{bvecVal}(\mathrm{syn}_{H_r}(y)) = 0$, and $y \oplus e_{v - 1}$ otherwise. Then \texttt{hammingDecode r y} is always a codeword (\texttt{hammingDecode\_mem}), lies at distance $\le 1$ from $y$ (\texttt{hammingDecode\_dist\_le\_1}), uniquely achieves radius~$1$ (\texttt{hammingCode\_unique\_nearest}), and recovers every codeword $c \in \mathrm{Ham}(r)$ corrupted by at most one bit flip (\texttt{hammingDecode\_correct\_1\_error}).
\end{enumerate}
\end{theorem}
\begin{proof}
All columns of $H_r$ are nonzero (\texttt{hammingCol\_ne\_zero}) and pairwise distinct (\texttt{hammingCol\_injective}) by \texttt{bvecVal\_natToBVec}, giving minimum distance $\ge 3$ via \texttt{kerH\_minDist\_ge\_3\_iff} and surjectivity of $\mathrm{syn}_{H_r}$ via \texttt{natToBVec\_bvecVal}. Exact order follows from \texttt{kerH\_card\_mul\_of\_surj}. For $r \ge 2$, $2^r - 1 \ge 3$ and $1 \oplus 2 \oplus 3 = 0$ bit-by-bit, giving the weight-$3$ codeword $e_0 \oplus e_1 \oplus e_2$. Since $V_2(2^r - 1, 1) = 1 + (2^r - 1) = 2^r$, perfection follows directly from \texttt{hammingCode\_card\_mul}. Finally, flipping bit $v - 1$ cancels the nonzero syndrome $\mathrm{syn}_{H_r}(y)$, and uniqueness follows from minimum distance $\ge 3$.
\end{proof}

\section{Extended Hamming Codes, $[8,4,4]$ Self-Duality, and Simplex Codes}

Appending a zero column to $H_r$ and an all-ones overall parity-check row yields the $(r+1) \times 2^r$ matrix $\widehat{H}_r$ (\texttt{extHammingH r}) and extended Hamming code $\widehat{\mathrm{Ham}}(r) := \ker(\widehat{H}_r)$ (\texttt{extHammingCode r}).

\begin{theorem}[Extended Hamming Codes and Self-Duality of {$[8,4,4]$}]
\leavevmode
\begin{enumerate}
\item Every codeword of $\widehat{\mathrm{Ham}}(r)$ has even weight (\texttt{extHammingCode\_even\_weight}).
\item For $r \ge 1$, $|\widehat{\mathrm{Ham}}(r)| = 2^{2^r - 1 - r}$ (\texttt{extHammingCode\_card}).
\item For all $r$, $\widehat{\mathrm{Ham}}(r)$ has minimum distance $\ge 4$ (\texttt{extHammingCode\_minDist\_ge\_4}); for $r \ge 2$, the explicit codeword $e_0 \oplus e_1 \oplus e_2 \oplus e_{2^r - 1}$ has weight~$4$ (\texttt{extHammingCode\_has\_weight\_4}), so $d_{\min} = 4$ exactly (\texttt{extHammingCode\_minDist\_eq\_4}).
\item The $[8, 4, 4]$ extended binary Hamming code $\widehat{\mathrm{Ham}}(3)$ is self-dual: $\widehat{\mathrm{Ham}}(3)^\perp = \widehat{\mathrm{Ham}}(3)$ (\texttt{extHamming3\_selfDual}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) comes from the last row $\mathbf{1}$ via \texttt{bdot\_bones\_right}. Columns of $\widehat{H}_r$ are nonzero and distinct (\texttt{extHammingCol\_ne\_zero}, \texttt{extHammingCol\_injective}), so $d_{\min} \ge 3$ and evenness forces $d_{\min} \ge 4$. Surjectivity of $\mathrm{syn}_{\widehat{H}_r}$ (\texttt{extHamming\_syndrome\_surj}) yields~(2). For~(4), we verify that the $4$ rows of $\widehat{H}_3$ are pairwise orthogonal (including self-orthogonal), so the row-combination map \texttt{rowCombo} embeds $\mathrm{BVec}(4)$ injectively (witnessed on columns $0, 1, 3, 7$) into both $\widehat{\mathrm{Ham}}(3)$ and $\widehat{\mathrm{Ham}}(3)^\perp$; comparing cardinalities ($16 = 16 = 16$) yields equality.
\end{proof}

Define the binary \emph{Simplex code} as the dual of the Hamming code: $\mathrm{Sim}(r) := \mathrm{Ham}(r)^\perp$ (\texttt{simplexCode r}).

\begin{theorem}[Simplex Codes, Plotkin Tightness, and Hamming Weight Enumerator]
For every $r \ge 1$:
\begin{enumerate}
\item $|\mathrm{Sim}(r)| = 2^r$ (\texttt{simplexCode\_card}), and every codeword is uniquely of the form $a^T H_r$ for $a \in \mathrm{BVec}(r)$ (\texttt{mem\_simplex\_iff\_rowCombo}).
\item \textbf{Constant Weight and Equidistance:} Every nonzero codeword of $\mathrm{Sim}(r)$ has exact weight $2^{r-1}$ (\texttt{simplex\_nonzero\_weight\_eq}), and every pair of distinct codewords lies at exact distance $2^{r-1}$ (\texttt{simplex\_is\_equidistant}).
\item \textbf{Exact Plotkin Tightness:} $\mathrm{Sim}(r)$ achieves equality in the Plotkin bound:
\[
|\mathrm{Sim}(r)| \cdot (2 \cdot 2^{r-1} - (2^r - 1)) = 2 \cdot 2^{r-1} \qquad (\texttt{simplex\_plotkin\_tight}).
\]
\item \textbf{Closed-Form Hamming Weight Enumerator:} For all $X, Y \in \mathbb{Z}$,
\begin{equation*}
\begin{aligned}
2^r \cdot W_{\mathrm{Ham}(r)}(X, Y)
&= (X + Y)^{2^r - 1} + (2^r - 1)(X + Y)^{2^{r-1} - 1}(X - Y)^{2^{r-1}} \\
&\qquad (\texttt{hamming\_weight\_enumerator}).
\end{aligned}
\end{equation*}
\end{enumerate}
\end{theorem}
\begin{proof}
Cardinality~(1) follows from \texttt{linearCode\_card\_mul\_dual} and \texttt{hammingCode\_card\_mul}. The row-combination map \texttt{rowCombo (hammingH r)} is injective because the standard basis vectors appear at columns $2^i - 1$ (\texttt{hamRowCombo\_injective}), and lands in $\mathrm{Sim}(r)$ (\texttt{rowCombo\_mem\_dual}), hence surjects by equal cardinality. For nonzero $a \in \mathrm{BVec}(r)$, character orthogonality over all of $\mathrm{BVec}(r)$ yields exactly $2^{r-1}$ vectors $u$ with $a \cdot u = 1$; since $a \cdot 0 = 0$, all $2^{r-1}$ are nonzero columns of $H_r$, proving~(2). Part~(3) is immediate from $2 \cdot 2^{r-1} - (2^r - 1) = 1$. Part~(4) applies \texttt{macwilliams\_identity} to $\mathrm{Sim}(r)$ together with \texttt{dual\_dual\_eq} and the two-value weight distribution $\{0, 2^{r-1}\}$ of $\mathrm{Sim}(r)$.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{CodingTheory.lean} (3{,}491 lines, 161{,}089 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} summarizes a representative subset of the 47 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Symmetry of Hamming distance & \texttt{hammingDist\_comm} & \texttt{propext} \\
Triangle inequality & \texttt{hammingDist\_triangle} & \texttt{propext, Classical.choice, Quot.sound} \\
Midpoint interpolation & \texttt{exists\_between\_hamming} & \texttt{propext, Classical.choice, Quot.sound} \\
Error detection iff $d \ge s+1$ & \texttt{detectsErrors\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Error correction iff $d \ge 2t+1$ & \texttt{correctsErrors\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Exact Hamming ball volume & \texttt{hammingBall\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Hamming (sphere-packing) bound & \texttt{hamming\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Singleton bound & \texttt{singleton\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Gilbert--Varshamov bound & \texttt{gilbert\_varshamov\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Plotkin bound & \texttt{plotkin\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Odd Plotkin refinement & \texttt{plotkin\_bound\_odd} & \texttt{propext, Classical.choice, Quot.sound} \\
Character orthogonality & \texttt{code\_char\_sum} & \texttt{propext, Classical.choice, Quot.sound} \\
MacWilliams identity & \texttt{macwilliams\_identity} & \texttt{propext, Classical.choice, Quot.sound} \\
Dual cardinality $|C||C^\perp| = 2^n$ & \texttt{linearCode\_card\_mul\_dual} & \texttt{propext, Classical.choice, Quot.sound} \\
Double-dual equality $(C^\perp)^\perp = C$ & \texttt{dual\_dual\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Total-weight identity & \texttt{linearCode\_total\_weight\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Parity-check $d \ge 3$ iff & \texttt{kerH\_minDist\_ge\_3\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Hamming code order & \texttt{hammingCode\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Hamming exact distance $3$ & \texttt{hammingCode\_minDist\_eq\_3} & \texttt{propext, Classical.choice, Quot.sound} \\
Hamming code perfection & \texttt{hammingCode\_isPerfect} & \texttt{propext, Classical.choice, Quot.sound} \\
Syndrome decoder correctness & \texttt{hammingDecode\_correct\_1\_error} & \texttt{propext, Classical.choice, Quot.sound} \\
Extended Hamming exact $d = 4$ & \texttt{extHammingCode\_minDist\_eq\_4} & \texttt{propext, Classical.choice, Quot.sound} \\
Self-duality of $[8,4,4]$ & \texttt{extHamming3\_selfDual} & \texttt{propext, Classical.choice, Quot.sound} \\
Simplex constant weight $2^{r-1}$ & \texttt{simplex\_nonzero\_weight\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Simplex Plotkin tightness & \texttt{simplex\_plotkin\_tight} & \texttt{propext, Classical.choice, Quot.sound} \\
Hamming weight enumerator & \texttt{hamming\_weight\_enumerator} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Selected entries from the Lean~4.37.1 kernel axiom audit of \texttt{CodingTheory.lean} (namespace \texttt{CodingTheory}; full 47-declaration log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}